\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=6.10in,textheight=8.82in,
            centering,headheight=15pt,headsep=19pt,footskip=26pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\DeclareMathSizes{10}{10}{8}{6}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{floorleft}{230A}
  \pdfglyphtounicode{floorright}{230B}
\fi
\usepackage{hyperref}
\definecolor{link}{RGB}{15,77,100}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={A sextic lower bound for the Hilbert number via nested limit cycles},
  pdfauthor={},pdfsubject={Hilbert's sixteenth problem},
  pdfkeywords={limit cycles, polynomial vector fields, Poincare map, Hilbert number}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\wdeg}{wdeg}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\I}{\mathcal I}
\newcommand{\D}{\mathcal D}
\newcommand{\identifier}[1]{{\fontencoding{T1}\ttfamily #1}}
\newcommand{\shorttitle}{A sextic lower bound for the Hilbert number}
\makeatletter
\def\ps@manuscript{%
  \def\@oddhead{\hfil\small\MakeUppercase{\shorttitle}\hfil\llap{\thepage}}%
  \def\@evenhead{\small\rlap{\thepage}\hfil\MakeUppercase{\shorttitle}\hfil}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-2.7ex plus -.8ex minus -.3ex}{1.45ex plus .3ex}%
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2ex plus -.6ex minus -.3ex}{.85ex plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\long\def\@makecaption#1#2{\vskip\abovecaptionskip
  {\small\noindent\textbf{#1.}\enspace#2\par}\vskip\belowcaptionskip}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries A sextic lower bound for the Hilbert number\\[2pt]
    via nested limit cycles\par}
\end{center}

\begin{abstract}
For every integer $n\ge58$ there is a real planar polynomial
vector field of degree $n$ with at least $(b^2-1)b^4$ nested
hyperbolic limit cycles, where $b=2\lfloor n/58\rfloor$.
Consequently the Hilbert number satisfies
$\liminf_{n\to\infty}H(n)/n^6\ge29^{-6}$. The counted cycles give
fixed points of one real analytic first-return map on a common
ray. To obtain the sixth power we use a short excursion of the
flow to raise a coordinate to a power much larger than the
degree of the field. Two turning points approximately cancel a polynomial
contribution to the displacement. The remaining oscillation
produces $b^4$ simple fixed points on each of $b^2-1$ disjoint
intervals. Lean~4 proofs verify the
main theorem, the degree of the complete trace and the bounds
on the prescribed count and on the number of equilibria.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.}
Primary 34C07. Secondary 34C05, 37C27.\par
\noindent\textit{Keywords.} Hilbert's sixteenth problem, polynomial vector
fields, limit cycles, Poincar\'e map.\par}

\section{Introduction}\label{sec:intro}

The second part of Hilbert's sixteenth problem asks how many limit
cycles a planar polynomial vector field of given degree can have and
how they can be arranged~\cite{Hilbert}. Write $H(n)$ for the supremum
of their number over real fields of degree at most $n$, allowing the
value $+\infty$. The degree is the larger of the total degrees of the
two components. A limit cycle is an isolated nonconstant periodic
orbit, counted by its image in the plane. Cycles are \emph{nested}
if their bounded complementary components are ordered by inclusion.

\begin{theorem}\label{thm:main}
For every integer $n\ge58$, put $b=2\lfloor n/58\rfloor$. There exists
a real planar polynomial vector field of degree exactly $n$ with at least
\[
                        N(n)=(b^2-1)b^4
\]
nested hyperbolic limit cycles. Each of these cycles intersects a
common open vertical ray transversely in a single point. The first-return map
is defined and real analytic at every point of the closed
segment between the extreme intersections.
In particular,
\begin{equation}\label{eq:asymp}
    N(n)=\frac{n^6}{29^6}+O(n^5),\qquad
    \liminf_{n\to\infty}\frac{H(n)}{n^6}\ge\frac{1}{29^6}.
\end{equation}
\end{theorem}

Smale~\cite[Problem~13]{Smale} asked whether $H(n)$ has a polynomial
upper bound. Gasull~\cite[p.~1348]{Gasull} records Lloyd's
conjecture~\cite[p.~198]{Lloyd} of an $O(n^3)$ upper bound
and remarks that $O(n^4)$ might be plausible. The quartic lower
bounds reported in recent preprints would already rule out the
cubic conjecture.
Theorem~\ref{thm:main} rules out the quartic suggestion as well.
Any polynomial upper bound must have degree at least six, even
when restricted to one nest.

Finiteness for an individual field follows from the work of
\'Ecalle and Ilyashenko~\cite{IlySurvey}. An unrefereed preprint
by OpenAI~\cite{OpenAI} claims uniform finiteness at each
degree, $H(n)<\infty$ for all $n$. Our lower bound requires
neither type of finiteness.

\newpage
\begin{remark}[A proposed upper bound]\label{rem:upper}
Theorem~\ref{thm:main} and the universal upper bound in
Pedregal~\cite[Theorem~1.2]{Pedregal} cannot both hold.
We refer to version~4 of an unrefereed preprint. Version~2
was withdrawn, and versions~3 and~4 each changed the title.
For even and odd $n>1$, respectively, the proposed bounds are
\[
 B_{\rm e}(n)=\tfrac12(5n^4-23n^3+43n^2-37n+14),\qquad
 B_{\rm o}(n)=B_{\rm e}(n)-(n-1)^2 .
\]
For instance, at $n=40\,600$ we have
\[
       \frac{N(n)}{n^4}=\frac{1\,400^2-1}{29^4}>\frac52
                                  >\frac{B_{\rm e}(n)}{n^4}.
\]
Among even degrees, $N(n)$ first exceeds the proposed bound at
$38\,570$ and exceeds it at every even degree from $38\,686$.
For odd degrees these thresholds are $38\,571$ and $38\,687$.

In fact, for $n\ge58$ the strict inequality holds precisely on
\[
 [38\,570,38\,574]\ \cup\ [38\,628,38\,661]\ \cup\ [38\,686,\infty).
\]
To see this, write $n=58k+j$ with $0\le j\le57$.
For either polynomial $B$ one has $0<xB'(x)<5B(x)$
for $x\ge58$, as is seen by expanding about $58$. Thus
$16k^4(4k^2-1)/B(58k+j)$ increases with $k\ge1$ for fixed
$j$. Indeed its logarithmic derivative is greater than $1/k$.
Since $B_{\rm o}\le B_{\rm e}$, it suffices to check
$N(58k)\le B_{\rm o}(58k)$ at $k=664$ and
$N(58k)>B_{\rm e}(58k+57)$ at $k=667$.
For $k=665,666$ the respective cutoffs are $a=38\,574,38\,661$.
Direct substitution gives $B_{\rm e}(a)<N(58k)\le B_{\rm o}(a+1)$.
\end{remark}

\subsection{Earlier lower bounds and the size of the improvement}
Christopher and Lloyd~\cite{CL} replicated cycles near several centers
to obtain a lower bound of order $n^2\log n$ for $H(n)$.
Itenberg and Shustin~\cite{IS} obtained this order by polynomial
patchworking. Li, Chan and Chung~\cite{LCC} corrected the count
in Christopher and Lloyd's construction, and Han and Li~\cite{HL} obtained
$\liminf_{n\to\infty}H(n)/(n^2\log_2 n)\ge1/2$.
\'Alvarez, Coll, De Maesschalck and Prohens~\cite{ACDP} reached
the same leading order using canard cycles. For small degrees,
Prohens and Torregrosa~\cite{PT} constructed three nests by
simultaneous bifurcation at three centers. In a recent preprint
Chen, He and Jia~\cite[Theorem~1.1]{CHJ} give three configurations
of twenty-five cycles in degree three. See also Li's
survey~\cite{LiSurvey}. Lu~\cite{Renewal} improved the coefficient
of $n^2\log_2 n$. Recent preprints of Qin and Sun~\cite{QS} and
Lu~\cite{Mechanical,Grid} give order $n^2(\log n)^2$, and
Liu, Qin and Sun~\cite{LQS} give order $n^{2.221004}$.

For a single nest, Otrokov~\cite{Otrokov} obtained a quadratic
lower bound near one singular point. Ilyashenko~\cite{Ily}
showed, in particular, that cycles can be placed arbitrarily close to
$n(n+1)/2-1$ prescribed ovals in one period annulus of a real
ultra-Morse Hamiltonian of degree $n+1$~\cite[Corollary~7.1]{IlySurvey}.
For odd $n$, De Maesschalck and Torregrosa~\cite[Theorem~1]{DMT}
produced at least $(n-1)^2/2$ limit cycles by slowing the motion
along circles, without asserting hyperbolicity. Cen, Chen and Zhang~\cite[Corollary~1.2]{CCZ}
obtain $4\lfloor(n-1)/2\rfloor^2$ hyperbolic limit cycles for
$n\ge3$ around the only finite equilibrium.

Recent preprints report quartic growth in one nest.
Lundberg~\cite[Theorem~1]{Lundberg} constructs $k^4$ nested
hyperbolic cycles in degree at most $12k$ for every $k\ge2$,
around the only equilibrium in the plane. His proof gives
degree at most $12k-3$. Lu, Ni and Wu obtain a
cubic bound~\cite{Cubic} and then a quartic one~\cite{LNW}.
Lu's single-edge construction~\cite[Theorem~1.1]{Lu} gives a
quartic leading coefficient $C_*\simeq0.00671090$.
Our fields can be chosen with $\Theta(n^2)$ equilibria, at least $3b^2-3$ of them inside every counted cycle
(Section~\ref{sec:eqpts}).

The improvement is asymptotic. For example, $N(58)=48$, whereas
Lundberg's construction with $k=5$ gives $625$ cycles in
degree at most $57$. Table~\ref{tab:compare} compares $N(n)$ with
monomials, using the indicated leading coefficients for the
quartic bounds. The thresholds do not compare the full finite-degree estimates.
We round $C_*$ up to $0.006711$.

\par
\begin{table}[htb]
\centering
\caption{Thresholds for $N(n)>B(n)$.}
\label{tab:compare}\smallskip
\begin{tabular}{@{}lrr@{}}
\toprule
Benchmark $B(n)$ & First $n$ & All $n$ from\\
\midrule
$n^2$             & $174$ & $232$\\
$(n/12)^4$        & $174$ & $290$\\
$0.006711\,n^4$   & $2\,030$ & $2\,146$\\
$n^4$             & $24\,418$ & $24\,534$\\
\bottomrule
\end{tabular}
\end{table}
Indeed $N(n)$ is constant from $58k$ through $58k+57$. For
$p=2,4$ and $j=0,57$ the ratio
\[
  \frac{N(58k+j)}{(58k+j)^p}
    =\frac{64k^{6-p}\big(1-1/(4k^2)\big)}{(58+j/k)^p}
\]
increases in $k$. Testing $j=0$ gives the first column of degrees.
Testing $j=57$ gives the first block on which the strict inequality
holds throughout, hence the second column.

\subsection{Where the exponent comes from}
Fix an even integer $b\ge2$ and set
\begin{equation}\label{eq:mk}
                         m=b^2,\qquad K=m^2+1 .
\end{equation}
We produce $K-1$ simple fixed points on each of $m-1$ disjoint
intervals of one transverse section. The main difficulty is to
produce $b^4$ sign changes of the displacement on each interval
while keeping the degree of the field of order $b$.

Let $g$ be a real rational function. On the intervals of interest
the equation $g(t)=s$ will have exactly two nonreal roots $w,\bar w$.
For $f(t)=g'(t)t^{K+1}$ consider the difference
\begin{equation}\label{eq:idea}
 \M(s)=\sum_{\substack{g(a)=s\\a\in\R}} f(a)-P(s)
      =-2\Rea f(w),\qquad
 P(s)=\sum_{\substack{g(t)=s\\t\in\C}} f(t).
\end{equation}
The sums count multiplicity. As $s$ traverses one interval, $w$
approximately traces an upper semicircle. The high power in $f$
then gives $K-1$ simple zeros of $\M$. Yet $P$ is a polynomial of
degree at most $m+1$. The order $m$ of the pole of $g$ at infinity
limits the growth of the trace there to $O(|s|^{1+K/m})$.

To realize the first sum in~\eqref{eq:idea}, we arrange that an oval
of energy $s$ crosses a line at every real preimage $a$. Near a
crossing the horizontal coordinate travels from $a$ to $a^K$ and
back in a limiting flow. A perturbation acting at the midpoint
changes the exit coordinate to first order by a multiple of
\[
                \frac{(a^K)^2}{K a^{K-1}}=\frac{a^{K+1}}{K}.
\]
The numerator comes from the factor $t^2$ in the perturbation $J$
of~\eqref{eq:coeff}, evaluated at $t=a^K$.
The denominator is the derivative of the inward map $a\mapsto a^K$.
Converting the change to energy supplies $g'(a)$. Two turning points
of the same oval supply the subtraction of $P$. After clearing
denominators, the field has weighted degree $O(m)$ with weights
$1,m$. A polynomial shear and approximation reduce the total degree
to at most $29b-1$.

\subsection{Relation to the quartic constructions}\label{sec:relation}

Several ingredients have antecedents. Lu, Ni and Wu
\cite[\S2]{Cubic}, \cite[\S3]{LNW} use separated scales on
which a high power of a conjugate pair dominates a sum over
enclosed roots. Lundberg~\cite[Lemmas~3--5]{Lundberg} isolates a
complex root by a weighted argument principle. We adapt his
polynomial shear in Section~\ref{sec:degree}. In Lu~\cite{Lu}
a different moving pole dominates on each interval, and a
straight chord approximates a polynomial correction common to them.

Here the flow samples the \emph{real} roots. Subtracting the
complete trace in~\eqref{eq:idea} cancels their contributions
exactly in the auxiliary function. In the field, two distant turns
approximate this subtraction, and a reversible passage produces
the power $a^K$ without putting a monomial of degree $K$ into
either component. These steps allow $K$ to grow quadratically in
$m$ while the trace degree grows only linearly. We prove the
ingredients we use and do not assume the results of the recent
lower-bound preprints.

Lu~\cite{Residue} gives a quartic upper bound when the first
variation of a return map is exactly represented by one moving
residue. Our scaled displacement only approximates the
auxiliary function~\eqref{eq:idea}. Section~\ref{sec:residue}
compares the hypotheses and the two degree counts.

\subsection{Parameters and order of limits}
Section~\ref{sec:branches} constructs $g$ and $\M$.
Section~\ref{sec:ovals} places the real preimages on a family of ovals
and approximates $P$ at their turning points. In
Sections~\ref{sec:field}--\ref{sec:return} we construct a rational
field with width $d>0$ and perturbation parameter $\eps$. At zero
width we obtain a limiting return map by composing local maps.
Its displacement vanishes at $\eps=0$, and its first variation
approximates a positive multiple of $\M$. We fix $\eps>0$ before
choosing $d>0$. This order matters because the return at $\eps=0$
need not be the identity for positive width.
Section~\ref{sec:degree} gives the polynomial field and the degree
bound.

Table~\ref{tab:notation} collects the main notation. The parameters
are chosen in the order $\lambda$, $R$, $\eps$, $d$, $\kappa$.
All choices after $b$ can depend on it.
\par
\begin{table}[htb]
\centering\caption{Coordinates and parameters of the construction.}
\label{tab:notation}\smallskip
\begin{tabular}{@{}ll@{}}
\toprule
Symbols & Role\\
\midrule
$b,\ m=b^2,\ K=m^2+1$ & Shear exponent, number of pole pairs, passage exponent\\
$\lambda,\ \ell_j,\ A_j,\ L_j$ & Separation parameter and ordered root scales\\
$g,\ W,\ P$ & Energy on $z=0$, sign polynomial, complete trace\\
$(t,z),\ F,\ s,\ \Sigma$ & Auxiliary plane, reference Hamiltonian, energy, lower ray\\
$R,\ S_R,\ P_R$ & Turn scale, correction polynomial, realized correction\\
$\eps,\ d,\ \rho,\ \mu,\ h$ & Perturbation, three widths, strip half-width\\
$u,\ \xi,\ \chi,\ T$ & Excursion variable, label, label map, inverse map\\
$\Pi_{R,d},\ \Phi_{R,d,\eps}$ & Return in energy and normalized displacement\\
$\kappa,\ (x,y)$ & Shear parameter and physical plane\\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{A trace with one missing conjugate pair}\label{sec:branches}

Throughout the proof $m,K$ are as in~\eqref{eq:mk}.

\begin{proposition}\label{prop:branches}
There exist a real rational function $g$ of degree $3m$, an even
real polynomial $W$ of degree at most $6m$, and disjoint compact
intervals $I_1,\dots,I_{m-1}\subset(0,m)$ with these properties.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item $g$ has $2m$ simple nonreal poles and a pole of order $m$ at
infinity with positive leading coefficient.
\item For $s\in\I=\bigcup_i I_i$, the equation $g(t)=s$ has $3m-2$
simple real roots $a$, all with $0<|a|<1$, and one simple nonreal
conjugate pair. On the closed segment joining $a$ to $a^K$,
$W$ has the strict sign of $-g'(a)$.
\item The trace $P$ in~\eqref{eq:idea} is a real polynomial of degree
at most $m+1$. On each $I_i$, $\M$ has at least $K-1$ simple zeros
in the interior.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $3m$ positive scales in increasing order,
\begin{equation}\label{eq:scales}
          \ell_1,A_1,\ell_2,A_2,\dots,\ell_m,A_m,L_1,\dots,L_m .
\end{equation}
Let the $j$th scale be $\lambda^{2(K+2)^{3m-j}}$, $0<\lambda<1$.
For consecutive scales $q,q'$ in positions $j,j+1$ we have
$q/(q')^K=\lambda^{4(K+2)^{3m-j-1}}\to0$ as $\lambda\downarrow0$.
Thus even the power of the larger scale dominates the smaller one. Put
\begin{equation}\label{eq:g}
   p_j^2=\ell_j A_j,\qquad
   g(t)=\sum_{j=1}^m\frac{p_j^2+A_jt}{t^2+p_j^2}
                    +\prod_{j=1}^m(1-t/L_j)-1 .
\end{equation}
The simple poles $\pm\ii p_j$ are distinct, with no cancellation.
The product has even degree $m$ and positive leading coefficient.
The pole orders sum to $3m$.

\medskip\noindent\emph{Complex preimages.}
For $1\le i<m$ define
\begin{align*}
 r_i&=\sqrt{A_i\ell_{i+1}},\qquad e_i=\sqrt{A_i/\ell_{i+1}},\\
 s_i(\theta)&=m-i+2e_i\cos\theta,\qquad
 \theta\in\Theta=\left[\frac{\pi}{2K},\,\pi-\frac{\pi}{2K}\right].
\end{align*}
Let $I_i=s_i(\Theta)$. These intervals are disjoint and lie in
$(0,m)$ for small $\lambda$. Between the scales $A_i$ and
$\ell_{i+1}$ we have
\begin{equation}\label{eq:gscaled}
     G_i(\zeta)=\frac{g(r_i \zeta)-(m-i)}{e_i}
                     \longrightarrow \zeta^{-1}+\zeta
\end{equation}
locally uniformly in $\C\setminus\{0\}$. Indeed, the $i$th summand
of~\eqref{eq:g} divided by $e_i$, and the $(i+1)$st after subtracting
$1$ and dividing by $e_i$, are respectively
\[
   \frac{\zeta+\ell_i/r_i}{\zeta^2+\ell_i/\ell_{i+1}},\qquad
   \frac{\zeta-(r_i/A_{i+1})\zeta^2}{1+(A_i/A_{i+1})\zeta^2}.
\]
Before division, earlier summands are $O(A_j/r_i)$, later ones
are $1+O(r_i/\ell_j)$, and the product is $1+O(r_i/L_1)$.
The errors vanish after division, since $r_i e_i=A_i$ and
$r_i/e_i=\ell_{i+1}$. By Cauchy's formula~\eqref{eq:gscaled}
holds with all complex derivatives.

The two solutions of $\zeta^{-1}+\zeta=2\cos\theta$ are
$\exp(\pm\ii\theta)$. They are simple and uniformly separated on
$\Theta$. Rouch\'e's theorem on disjoint small circles around them,
uniformly in $\theta$ by compactness, gives simple conjugate roots
$\zeta_i(\theta),\overline{\zeta_i(\theta)}$ of $G_i(\zeta)=2\cos\theta$,
with $\zeta_i\to\exp(\ii\theta)$ uniformly. Since
$\zeta_i'=-2\sin\theta/G_i'(\zeta_i)$, the convergence is in $C^1(\Theta)$.
Writing $w_i=r_i \zeta_i$, we obtain in the same norm
\begin{equation}\label{eq:profile}
 \frac{-2\Rea f(w_i)}{e_i r_i^K}
  =-2\Rea\!\left[\zeta_i^{K+1}G_i'(\zeta_i)\right]
  \longrightarrow 4\sin(K\theta)\sin\theta .
\end{equation}

\medskip\noindent\emph{Real preimages.}
For $s\in I_i$ there is a simple real root $a$ on each scale $q$
in Table~\ref{tab:scales}. The limits are uniform in $s$.
\par
\begin{table}[htb]
\centering\caption{Real preimages on the $i$th energy interval as $\lambda\downarrow0$.}
\label{tab:scales}\smallskip
\begin{tabular}{@{}lccc@{}}
\toprule
Scale $q$ & Indices & Limit of $a/q$ & $\sgn g'(a)$\\
\midrule
$\ell_j$ & $j\ne i+1$ & $j-i-1$ & $+1$\\
$A_j$    & $j\ne i$   & $1/(j-i)$ & $-1$\\
$L_1$    &             & $-(m-i)$ & $-1$\\
$L_j$    & $j\ge2$    & $1$ & $(-1)^j$\\
\bottomrule
\end{tabular}
\end{table}
In fact, on compact real $\zeta$-intervals avoiding zero, $g(\ell_j \zeta)$
and $g(A_j \zeta)$ converge in $C^1$ to $m-j+1+\zeta$ and $m-j+1/\zeta$,
respectively. This follows by separating the $j$th summand from
the earlier ones, which vanish, and the later ones, which tend
to~$1$. The limit of $g(L_1\zeta)$ is $-\zeta$. For $j\ge2$,
\[
     \frac{g(L_j \zeta)-s}{\prod_{h<j}(-L_j/L_h)}
                       \longrightarrow \zeta^{j-1}(1-\zeta)
\]
in $C^1$ near $\zeta=1$. Each entry in the table thus comes from a
simple zero of a limiting equation. The omitted indices correspond
to the two scales on either side of $r_i$.

All the listed roots satisfy $q/(2m)<|a|<2mq<1$ for small $\lambda$.
Hence they are distinct. Together with $w_i,\bar w_i$ they exhaust the
degree $3m$. By~\eqref{eq:idea} and~\eqref{eq:profile}, the simple zeros
$\theta=j\pi/K$, $1\le j<K$, of the limiting profile persist as simple
zeros of $\M\circ s_i$. Indeed one can take disjoint closed neighborhoods
on which the derivative has strict constant sign and the endpoint values
have opposite signs. These conditions are open in $C^1$. Since
$s_i'\ne0$, the resulting zeros in energy are simple as well.

\medskip\noindent\emph{Signs along the excursions.}
For each $q$ in~\eqref{eq:scales} set
$\mathcal S_q=[(q/(2m))^K,2mq]$. As $K$ is odd, the segment from $a$ to $a^K$
lies in $\{|t|\in \mathcal S_q\}$. The intervals $\mathcal S_q$ are disjoint for small
$\lambda$, since $q/(q')^K\to0$ for consecutive scales. The sign
required of $W$ on each of them is independent of $i$. It is negative
on the $m$ scales $\ell_j$ and the $m/2$ even-indexed scales $L_j$.
Enlarge each $\mathcal S_q$ slightly to an open interval $(q_-,q_+)$, keeping
them positive and disjoint. Take the product of
$(t^2-q_-^2)(t^2-q_+^2)$ over the scales requiring negative sign.
This gives the desired $W$ of degree $6m$. A single small $\lambda$
suffices for all the preceding conclusions.

\medskip\noindent\emph{Degree of the trace.}
For any $s_0\in\C$, enclose the distinct preimages of $s_0$ in
small disjoint disks avoiding the poles of $g$. All finite poles
of $f$ are poles of $g$, so $f$ is holomorphic in these disks.
Write $\Gamma$ for
the union of their positively oriented boundaries. For $s$ near
$s_0$ the residue theorem gives
\[
              P(s)=\frac{1}{2\pi\ii}\int_\Gamma
                    \frac{f(t)g'(t)}{g(t)-s}\,\dd t .
\]
Thus $P$ is entire, including at critical values, and is real on
$\R$ by conjugation. As $|s|\to\infty$, all roots of $g(t)=s$
approach the pole set of $g$. Near a simple finite pole
$f(t)=O(|s|^2)$. Near infinity $|t|=O(|s|^{1/m})$ and
$f(t)=O(|t|^{m+K})$. Since $m\ge2$, Cauchy's estimates give
\begin{equation*}
             \deg P\le\max\{2,1+\lfloor K/m\rfloor\}=m+1.\qedhere
\end{equation*}
\end{proof}

The following refinement is used only in Section~\ref{sec:balance}.

\begin{lemma}\label{lem:exact-trace}
Fix $g$ as in~\eqref{eq:g} and write $k=mq+r$ with integers
$q\ge2$ and $0\le r<m$. Let $P_k(s)$ be the sum of
$g'(t)t^{k+1}$ over the complex preimages of $s$, counted with
multiplicity. Then $\deg P_k=q+1$ and its leading coefficient is
positive. In particular, $\deg P=m+1$.
\end{lemma}

\begin{proof}
The same growth estimate gives $\deg P_k\le q+1$. To see equality, compute
the sum of residues at the preimages of $s$ as minus the sum
at the poles of $g$, including infinity. In the latter sum
expand $(g-s)^{-1}=\sum_{j\ge0}s^j/g^{j+1}$. For the
coefficient of $s^{q+1}$ the resulting integrand is
$t^{k+1}(g')^2/g^{q+2}$, regular at the finite poles since
$q+2\ge4$.

Put $c_m=\prod_j L_j^{-1}$, $v=1/t$ and
$\mathcal G(v)=\prod_j(1-L_jv)$. At infinity,
$g(t)=c_m t^m(\mathcal G(v)+O(v^m))$. The negative residue
is the coefficient of $t^{-1}$ in the integrand. Substitution
gives
\[
 [s^{q+1}]P_k=c_m^{-q}[v^r]\,
   \mathcal G(v)^{-q}
   \left(m+\sum_j\frac{L_j v}{1-L_jv}\right)^2>0 .
\]
Indeed the omitted terms have order at least $m>r$ in the
series after factoring out $t^{r-1}$, and the inverse product
has strictly positive Taylor coefficients.
\end{proof}

\section{A period annulus and two turning points}\label{sec:ovals}

Fix the data of Proposition~\ref{prop:branches}. We work in auxiliary
coordinates $(t,z)$, where $t$ is a spatial coordinate and dots denote
time derivatives. For $R>0$ consider the Hamiltonian and its field
\begin{align}
 F(t,z)&=g(t)+z+\frac{z^2}{4R}
        =g(t)-R+\frac{(z+2R)^2}{4R},\label{eq:F}\\
 (\dot t,\dot z)&=(D(z),-g'(t)),\qquad D(z)=1+\frac{z}{2R}.
 \label{eq:ref}
\end{align}
The two horizontal lines $z=0$ and $z=-2R$ play different roles.
On the first, $F=g(t)$. On the second, $\dot t=0$ and $F=g(t)-R$.

Choose $M>m+2+\max_{|t|\le2}|g(t)|$. The margin
ensures that the rectangle $|t|\le2,\ |z|\le1$ lies between the
extreme energy levels for large $R$. Since $g(t)\to+\infty$ at both
ends of the real line and is strictly monotone sufficiently far out,
for all large $R$ and all $|s|\le M$ the equation $g(t)=R+s$ has
just two real roots $\alpha_-(s)<-2<2<\alpha_+(s)$. They are simple,
with $\sgn g'(\alpha_\pm)=\pm1$. Indeed one can take $R-M$ larger
than the maximum of $g$ on a compact interval containing $[-2,2]$
and all real critical points. The level $F=s$ is a single smooth oval
with arcs
\[
       z=-2R\pm2\sqrt{R(R+s-g(t))},\qquad
       \alpha_-(s)\le t\le\alpha_+(s).
\]
It is traversed to the right on the upper arc and to the left on
the lower. These regular levels form a compact annulus
$\A=\{|F|\le M\}$. The open ray
\begin{equation}\label{eq:section}
                        \Sigma=\{(0,z):z<-2R\}
\end{equation}
meets each oval once on the lower arc. We use $s=F(0,z)$ as section
coordinate, since $\partial_z F=D<0$ there.

For $s\in\I$ the upper arc meets $z=0$ transversely at all $3m-2$
real preimages of $s$. The entire horizontal segment from $(a,0)$
to $(a^K,0)$ lies in the interior of $\A$, by the choice of $M$
and the bound $|a|<1$. Thus the annulus has room for excursions
away from the reference oval, even when the energy interval $I_i$
is very short. Figure~\ref{fig:geometry} shows the two geometries.

\begin{figure}[htbp]
 \centering
 \setlength{\unitlength}{.00226\linewidth}
 \begin{picture}(428,143)
 \small
 \put(151,135){\makebox(0,0){(a) Reference oval}}
 \put(359,135){\makebox(0,0){(b) Local excursion}}
 \put(43,111){\makebox(0,0)[r]{$z=0$}}
 \put(43,68){\makebox(0,0)[r]{$z=-2R$}}
 {\color{black!55}\linethickness{.45pt}
  \put(49,111){\line(1,0){210}}
  \put(51,68){\line(1,0){85}}
  \put(140,68){\line(1,0){113}}
  \put(317,68){\line(1,0){98}}
  \multiput(405,18)(0,5){20}{\line(0,1){3}}}
 \linethickness{.85pt}
 \qbezier(51,68)(51,105)(82,105)
 \qbezier(222,105)(253,105)(253,68)
 \qbezier(51,68)(51,31)(82,31)
 \qbezier(222,31)(253,31)(253,68)
 \multiput(82,105)(28,0){5}{\begin{picture}(28,12)
    \qbezier(0,0)(3.5,0)(7,6)\qbezier(7,6)(10.5,12)(14,12)
    \qbezier(14,12)(17.5,12)(21,6)\qbezier(21,6)(24.5,0)(28,0)
 \end{picture}}
 \multiput(82,19)(28,0){5}{\begin{picture}(28,12)
    \qbezier(0,12)(3.5,12)(7,6)\qbezier(7,6)(10.5,0)(14,0)
    \qbezier(14,0)(17.5,0)(21,6)\qbezier(21,6)(24.5,12)(28,12)
 \end{picture}}
 \multiput(89,111)(14,0){10}{\makebox(0,0){$\bullet$}}
 \put(51,68){\makebox(0,0){$\blacktriangle$}}
 \put(253,68){\makebox(0,0){$\blacktriangledown$}}
 \put(61,76){\makebox(0,0)[l]{$\alpha_-(s)$}}
 \put(243,76){\makebox(0,0)[r]{$\alpha_+(s)$}}
 \put(138,68){\makebox(0,0){$\circ$}}
 \put(138,66){\line(0,-1){63}}
 \put(138,31){\makebox(0,0){$\bullet$}}
 \put(145,8){\makebox(0,0)[l]{$\Sigma$}}
 \put(311,68){\makebox(0,0)[r]{$0$}}
 {\color{black!55}\linethickness{.45pt}
   \put(317,17){\line(0,1){98}}
   \put(415,68){\line(1,0){7}}
   \qbezier(314,110)(315.5,112.5)(317,115)
   \qbezier(317,115)(318.5,112.5)(320,110)
   \qbezier(417,65)(419.5,66.5)(422,68)
   \qbezier(422,68)(419.5,69.5)(417,71)}
 \put(311,111){\makebox(0,0)[r]{$z/\rho$}}
 \put(423,79){\makebox(0,0){$t$}}
 \qbezier(402,117)(399,88)(360,78)
 \qbezier(360,78)(327,70)(327,68)
 \qbezier(327,68)(327,66)(360,58)
 \qbezier(360,58)(399,48)(402,19)
 \put(327,68){\makebox(0,0){$\bullet$}}
 \put(327,53){\makebox(0,0){$a^K$}}
 \put(411,58){\makebox(0,0)[l]{$a$}}
 \end{picture}
 \caption{Two views of the construction, drawn schematically.
 (a) On a selected level for $m=4$ the upper arc crosses $z=0$ ten
 times. Triangles indicate the direction of motion at the turns. (b) The unperturbed limiting
 passage at a positive root $a$, in coordinates $(t,z/\rho)$
 from Section~\ref{sec:field}. The dashed line is $t=a$.
 At $z=0$ the trajectory reaches $t=a^K$.}
 \label{fig:geometry}
\end{figure}

\begin{lemma}\label{lem:turns}
For all large $R$ there is a real polynomial $S_R$ of degree at most
$2m+3$ such that
\begin{equation}\label{eq:traceapprox}
 P_R(s):=\frac{S_R(\alpha_+(s))-S_R(\alpha_-(s))}{2}
          \longrightarrow P(s)\quad\text{in } C^1([-M,M])
\end{equation}
as $R\to\infty$.
\end{lemma}

\begin{proof}
Write $g(t)\sim c_m t^m$ at infinity, $c_m>0$, and put
\begin{align*}
 T_R&=(R/c_m)^{1/m},\\
 Q_R(t)&=\frac{mR}{2T_R^2}(t-\alpha_+(0))(t-\alpha_-(0)),\qquad
 S_R(t)=\frac{t}{T_R}P(Q_R(t)).
\end{align*}
The polynomial $S_R$ uses the turns at energy zero, so the
same coefficients work for every $s$. The quadratic $Q_R$
recovers the energy at both turns. In fact,
uniformly for $|s|\le M$, the leading terms of $g$ and $g'$ give
\[
    \alpha_\pm(s)/T_R\longrightarrow\pm1,\qquad
    g'(\alpha_\pm(s))T_R/(mR)\longrightarrow\pm1 .
\]
Since $\alpha_\pm'=1/g'(\alpha_\pm)$, the first convergence holds
in $C^1$. Moreover,
\[
 (Q_R\circ\alpha_\pm)'(s)
 =\frac{mR}{T_R g'(\alpha_\pm(s))}
    \frac{2\alpha_\pm(s)-\alpha_+(0)-\alpha_-(0)}{2T_R}
 \longrightarrow 1 .
\]
Both compositions vanish at $s=0$, so they converge to $s$ in
$C^1$. Multiplication by $\alpha_\pm/T_R$ supplies opposite signs
at the two turns, giving~\eqref{eq:traceapprox}. The degree bound
follows from $\deg P\le m+1$.
\end{proof}

\section{A reversible passage that generates the power}\label{sec:field}

We first describe the excursion in Figure~\ref{fig:geometry}(b).
For a width $\rho>0$ put
\begin{equation}\label{eq:u}
              u=\frac{z^2}{z^2+\rho^2},\qquad c=\frac{2K}{K-1}.
\end{equation}
As $z$ goes through zero in either direction, $u$ goes from near
$1$ to $0$ and back. Consider the equation
\begin{equation}\label{eq:B0}
 \frac{\dd t}{\dd u}=C_0(t,u),\qquad
 C_\rho(t,u)=
 \frac{t(1-t^2)}{cu+(c-2)(1-u)t^2+\rho(1-u)} .
\end{equation}
Here $C_0$ denotes the expression at $\rho=0$. For $t\ne0$ and
$0\le u\le1$ define
\begin{equation}\label{eq:chart}
                 \chi(t,u)=t\,[u+(1-u)t^2]^{-1/c}.
\end{equation}
Writing $\Delta=u+(1-u)t^2$, we have
\[
   \chi_t=\Delta^{-1/c-1}\big[u+(1-2/c)(1-u)t^2\big]>0,\qquad
   \chi_u+\chi_t C_0=0 .
\]
Thus $\xi=\chi(t,u)$ is constant along~\eqref{eq:B0}.
At fixed $u$, $\chi$ tends to zero as $t\to0$ and fixes $\pm1$.
Write $t=T(\xi,u)$ for its inverse on $0<|\xi|<1$.
Since $1-2/c=1/K$ and $K$ is odd,
\begin{equation}\label{eq:power}
 T(\xi,1)=\xi,\qquad T(\xi,0)=\xi^K,\qquad
 \chi_t(\xi^K,0)=\frac{1}{K\xi^{K-1}} .
\end{equation}
For $0<|\xi|<1$, the path lies on the segment between $\xi$ and
$\xi^K$, by the sign of $C_0$ there. The second half of the
excursion retraces the first in the $(t,u)$ coordinates.

To realize this passage as a limit of smooth rational fields,
for $0<d<1$ set
\[
                     \rho=d^2,\qquad \mu=d^4 .
\]
The vertical velocity changes on scale $d$ to keep its sign
during the excursion. The excursion takes place on scale $\rho$,
and a horizontal perturbation acts on scale $\mu$ near its midpoint.
In Sections~\ref{sec:pass}--\ref{sec:return} the strip half-width
will be $h=d^{1/4}$. We need $\mu\ll\rho\ll d\ll h$, so that the
three effects occur successively. We also need
\[
       d^2/h^2,\quad \rho^2/h^3,\quad \mu/h^2,\quad d/h^2
                      \longrightarrow0 .
\]
These estimates give convergence outside the strips in
\eqref{eq:tail} and at the turns. The chosen powers satisfy
them all. With $R$ fixed and sufficiently large, define
\begin{align}
 Z&=\frac{-z^2 g'(t)+d^2 W(t)}{z^2+d^2},\notag\\
 \Omega&=\frac{2z\rho^2t(1-t^2)}
  {(z^2+\rho^2)\big(cz^2+(c-2)\rho^2t^2+\rho^3\big)},\notag\\
 J&=\frac{\mu W(t)^2 t^2}{z^2+\mu^2 W(t)^2+\mu^4},\qquad
 B=\frac{d\,S_R(t)}{2K\big((z+2R)^2+d^2\big)}.
 \label{eq:coeff}
\end{align}
The field is
\begin{equation}\label{eq:rat}
            \dot t=D+Z\Omega+\eps J-\eps B,\qquad \dot z=Z .
\end{equation}
All denominators are positive on the real plane, since $c>2$.
The $\mu^4$ term in $J$ ensures positivity even where $z=W(t)=0$.
Off the two lines $z=0,-2R$, the field tends to~\eqref{eq:ref}
smoothly on compact sets as $d\downarrow0$, for bounded $\eps$.

The factor $Z$ in front of $\Omega$ ensures that when $z$ is used as
independent variable the excursion term is precisely
$\Omega=u_z C_\rho(t,u)$. The additional $\rho(1-u)$ in $C_\rho$
regularizes the formula at $(t,u)=(0,0)$. The numerator of $J$
contains the square of the horizontal coordinate, which is near
$a^{2K}$ at the midpoint of the unperturbed passage. The factors
involving $W$ compensate for the crossing speed $|W|$. The last term $-\eps B$
acts at the two turns to produce the correction of
Lemma~\ref{lem:turns}. We next compute the resulting transition maps.

\section{Limits of the local transition maps}\label{sec:pass}

Set $h=d^{1/4}$. Fix the data of Sections~\ref{sec:branches}--\ref{sec:field}
and a radius $R$ as in Section~\ref{sec:ovals}. For a crossing
$(a_*,z_0)$ of a reference oval, where $z_0=0$ or $-2R$, put
$\eta=-\sgn g'(a_*)$. Identify the two sections
$z=z_0-\eta h$ and $z=z_0+\eta h$ with copies of the real line
by projection onto $t$. Write $p_{z_0,d}(a,\eps)$ for the
abscissa at the first positive-time hit of the second section
by the solution of~\eqref{eq:rat} from $(a,z_0-\eta h)$.

\begin{proposition}\label{prop:pass}
For every crossing $(a_*,z_0)$ at energy in $\I$ there are a
closed interval $I_*$ with $a_*$ in its interior and constants
$\eps_*,d_*>0$ with the following properties. Put
$B_*=I_*\times[-\eps_*,\eps_*]$. For every $0<d<d_*$ the
passage $p_{z_0,d}$ exists on a neighborhood of $B_*$ and
$\eta\dot z>0$ on each passage arc. There is a $C^2$ function
$p_{z_0}$ on a neighborhood of $B_*$ such that
\[
             \|p_{z_0,d}-p_{z_0}\|_{C^1(B_*)}\longrightarrow0
                 \qquad(d\downarrow0).
\]
The norm includes both the entrance and the parameter derivatives.
For all $a\in I_*$, $p_{z_0}(a,0)=a$, and the energy at the
limiting exit $(p_{z_0}(a,\eps),z_0)$ satisfies
\begin{equation}\label{eq:twochanges}
 \left.\partial_\eps F(p_{z_0}(a,\eps),z_0)\right|_{\eps=0}
   =\begin{cases}
       \pi f(a)/K,& z_0=0,\\[2pt]
       -\pi\,\sgn g'(a)\,S_R(a)/(2K),& z_0=-2R .
     \end{cases}
\end{equation}
For $z_0=-2R$ the same assertions hold at both turns for
every energy in $[-M,M]$.
\end{proposition}

\subsection{Dependence of the exit point on the equation}

In each strip we rescale the height and solve a scalar equation
$\dd q/\dd v=G_d(v,q,\eps)$ from $v=-\eta V_d$ to $v=\eta V_d$,
where $V_d>0$ and $V_d\to\infty$. Extend $G_d$ by zero for
$|v|>V_d$. The next lemma allows for jumps at the two endpoints.
For a compact rectangle $\mathcal B=\mathcal X_0\times[-E_0,E_0]$, where
$\mathcal X_0$ is a nondegenerate compact interval and $E_0>0$, use the norm
\[
       \|G\|_{1,2}=\int_{\R}\max_{0\le j\le2}
           \sup_{(q,\eps)\in\mathcal B}\|D_{(q,\eps)}^j
                     G(v,q,\eps)\|\,\dd v .
\]
Use Euclidean operator norms and interpret $j=0$ as the function itself.

\newpage
\begin{lemma}\label{lem:exit}
Fix $\eta\in\{-1,1\}$. Suppose the extended $G_d$ are piecewise
continuous in $v$ with values in $C^2(\mathcal B)$, with finitely
many pieces and finite one-sided limits. Assume
$\|G_d-G_0\|_{1,2}\to0$, $G_0(v,q,0)=0$, and
\[
       \widehat G_0(\tau,q,\eps)=
       \eta\sec^2\tau\,G_0(\eta\tan\tau,q,\eps)
\]
extends to a $C^2$ function on $[-\pi/2,\pi/2]\times\mathcal B$.
For every compact interval $\mathcal X_1\subset\operatorname{int}\mathcal X_0$
there are $0<E_1<E_0$ and $d_1>0$ such that, for $0<d<d_1$,
the exit maps exist on a neighborhood of $\mathcal X_1\times[-E_1,E_1]$
and converge on this closed rectangle in $C^1$ as $d\downarrow0$.
The limit is the $C^2$ exit map of $\widehat G_0$ from $-\pi/2$ to $\pi/2$.
\end{lemma}

\begin{proof}
Define $\widehat G_d$ by the same substitution, with value zero
at $\pm\pi/2$. Solutions are constant before and after the rescaled
strip. Integration of the absolute Jacobian of the substitution
preserves all the integrated norms, including that of the difference.
Write $\Delta_d=\|G_d-G_0\|_{1,2}$. Fix $C\ge1$ bounding
$\|G_0\|_{1,2}$ and $\|G_d\|_{1,2}$ for all sufficiently small $d>0$.
Since $G_0(v,q,0)=0$, we have
\[
 \int_{-\pi/2}^{\pi/2}\sup_{q\in \mathcal X_0}
             |\widehat G_d(\tau,q,\eps)|\,\dd\tau
       \le \Delta_d+C|\eps|.
\]
Choose $E_1$ and then $d_1$ so that the right side is less than
half the distance from $\mathcal X_1$ to the boundary of $\mathcal X_0$, for
$|\eps|\le E_1$ and $0<d<d_1$. The estimate also holds at $d=0$
with $\Delta_0=0$. A solution cannot reach the boundary. Local
existence, uniqueness and continuation on each continuity interval,
with the same terminal and initial value at a jump, give a solution
over the whole time interval. The strict margin allows both initial
coordinates to vary in an open neighborhood of the smaller rectangle.

Adjoin $\eps$ as a state with derivative zero. Denote the resulting
vector field by $\mathcal V_j=(\widehat G_j,0)$ and the solutions with
common initial state by $X_j$, $j=0,d$. Throughout, the supremum
norm on solutions includes time and the smaller initial rectangle.
Subtract the integral equations, adding and subtracting $\mathcal V_d(\tau,X_0)$.
Gronwall's inequality gives
\[
                   \|X_d-X_0\|_\infty\le e^C\Delta_d.
\]
Differentiation with respect to initial data on each piece and the
chain rule at the fixed break times give $Y_j'=\mathsf M_jY_j$,
$Y_j(-\pi/2)=\mathrm{Id}$, where $Y_j$ is the initial-state
Jacobian and $\mathsf M_j(\tau)=D_X\mathcal V_j(\tau,X_j(\tau))$. Hence
$\|Y_j\|_\infty\le e^C$. By the integrated second derivative bound,
uniformly in the initial state,
\[
        \int\|\mathsf M_d-\mathsf M_0\|\,\dd\tau
                  \le \Delta_d+C\|X_d-X_0\|_\infty .
\]
The equation for $Y_d-Y_0$ has linear part $\mathsf M_d(Y_d-Y_0)$,
forcing $(\mathsf M_d-\mathsf M_0)Y_0$ and zero initial data. Another application
of Gronwall gives
\[
        \|Y_d-Y_0\|_\infty\le e^{2C}(1+Ce^C)\Delta_d .
\]
Evaluating at $\pi/2$ gives the two derivative limits. The $C^2$
dependence of the limiting flow on initial data gives the asserted
regularity of its exit map.
\end{proof}

We now prove Proposition~\ref{prop:pass} by applying the lemma
separately at each of the two heights.

\subsection{Crossings of the real branches}

Take a closed interval $\mathcal X_0$ of labels $\xi$ about the real preimage $a_*$,
small enough that $0<|\xi|<1$, $-g'(\xi)$ has sign $\eta$, and
$W$ has sign $\eta$ on the segments from $\xi$ to $\xi^K$. This is
possible by the strict inequalities of Proposition~\ref{prop:branches}.
Use $t=T(\xi,u)$ in the whole strip $|z|\le h$. On the resulting
compact range $|t|$ and $|W(t)|$ are bounded below by positive
constants, and all derivatives of $T$ and $\chi$ are bounded.

The sign of $-g'(t)$ may change along the excursion. Nevertheless
$\eta Z$ is bounded below by a positive constant throughout the
chart for small $d$. If $|z|\le d^{3/2}$ then $Z=W(t)+O(d)$.
If $|z|\ge d^{3/2}$ then $1-u\le d$, so $t=\xi+O(d)$ and both
$-g'(t)$ and $W(t)$ have sign $\eta$ and are bounded away from
zero. Their convex combination $Z$ has the same properties.
Derivatives of $1/Z$ in $\xi$ at fixed $z$ are uniformly bounded
as well.

Using $z$ as independent variable in~\eqref{eq:rat} and
$\chi_u+\chi_t C_0=0$, we obtain
\begin{equation}\label{eq:inner}
 \frac{\dd\xi}{\dd z}
   =\chi_t\frac{D-\eps B}{Z}
       +\chi_t u_z(C_\rho-C_0)
       +\eps\,\chi_t\frac{J}{Z}.
\end{equation}
Here $t=T(\xi,u)$ wherever it occurs on the right. The first
two terms have integrated $C^2$ norms in $(\xi,\eps)$ of order
$O(h)$ and $O(\rho)$, respectively. Indeed $B=O(d)$ in this strip,
$C_\rho-C_0=O(\rho)$ on the chart, both with state derivatives,
and $\int_{-h}^h|u_z|\,\dd z\le2$.

Set $v=z/\mu$ and extend the rescaled equation by zero for
$|v|>h/\mu$. The third term, including the factor $\mu$ from
rescaling, is
\[
  \eps\,\frac{\chi_t W(t)^2t^2}{Z\,[v^2+W(t)^2+\mu^2]} .
\]
For fixed $v$ we have $u\to0$, $t\to\xi^K$ and
$Z\to W(\xi^K)$, with two state derivatives. The $C^2$ norm
of the rescaled term is at most $C/(1+v^2)$, by the lower bounds
for $|W|$ and $|Z|$. Dominated convergence and~\eqref{eq:power}
therefore give $L^1(\dd v;C^2)$ convergence of~\eqref{eq:inner}
after rescaling to
\begin{equation}\label{eq:impulse}
                  \frac{\dd\xi}{\dd v}=
 \frac{\eps}{K}\frac{W(\xi^K)\xi^{K+1}}{v^2+W(\xi^K)^2}.
\end{equation}
In the $\tau$ variable the denominator is
$\sin^2\tau+W(\xi^K)^2\cos^2\tau$, which is bounded away from
zero. Choose $\mathcal X_1$ strictly inside $\mathcal X_0$ and $I_*$ strictly
inside $\mathcal X_1$, both containing $a_*$ in their interiors. Apply
Lemma~\ref{lem:exit} with $V_d=h/\mu$. At either strip boundary
$u=u_h=h^2/(h^2+\rho^2)\to1$. The entrance change
$a\mapsto\chi(a,u_h)$ thus maps $I_*$ into $\mathcal X_1$ for small $d$.
This change and the exit change $\xi\mapsto T(\xi,u_h)$ tend
to the identity with two derivatives there and on the compact
range of exit labels, respectively. By the chain rule the maps
in entrance abscissa and parameter converge on $B_*$ in $C^1$,
taking $\eps_*<E_1$ and $d_*$ sufficiently small. Their limit
$p_0(a,\eps)$ is the exit value of~\eqref{eq:impulse} with
entrance label $a$.

At $\eps=0$ the solution is constant. Differentiating at that
parameter value gives
\[
   \partial_\eps p_0(a,0)=\frac{a^{K+1}}{K}
        \int_{-\eta\infty}^{\eta\infty}
          \frac{W(a^K)}{v^2+W(a^K)^2}\,\dd v
        =\frac{\pi}{K}\,a^{K+1}.
\]
The direction of integration cancels the sign of $W$.
Multiplying by $g'(a)$ gives the energy derivative in the
first line of~\eqref{eq:twochanges}.

\subsection{Crossings at the turns}

For $|s|\le M$, take $\mathcal X_0$ about $a_*=\alpha_\pm(s)$ with
$\eta(-g')$ bounded below by a positive constant there. We have $Z\to-g'(t)$ smoothly for
$z$ near $-2R$, and $|Z|$ is bounded below. In the equation
for $\dd t/\dd z$ the terms $D/Z+\Omega+\eps J/Z$ are bounded with
two state and parameter derivatives. Their integrated norms on
$|z+2R|\le h$ are $O(h)$. Set $v=(z+2R)/d$. After rescaling,
the remaining term is
\[
                    -\frac{\eps S_R(t)}{2K Z(1+v^2)}.
\]
As before, its $C^2$ norm is bounded by $C/(1+v^2)$. With zero
extension past $|v|=h/d$, the limiting equation in the norm of
Lemma~\ref{lem:exit} is
\begin{equation}\label{eq:turnflow}
                   \frac{\dd t}{\dd v}=
               \frac{\eps S_R(t)}{2K g'(t)(1+v^2)} .
\end{equation}
Its right-hand side in the $\tau$ variable is smooth. Apply
Lemma~\ref{lem:exit} with $V_d=h/d$ and $\mathcal X_1=I_*$ strictly
inside $\mathcal X_0$ about $a_*$. Here $q=t$ at both boundaries. For
$a\in I_*$ the limiting exit equals $a$ at zero perturbation.
Differentiating there gives
\[
       g'(a)\partial_\eps p_{-2R}(a,0)
                  =\frac{\eta\pi}{2K} S_R(a).
\]
Since $\eta=-\sgn g'(a)$, this gives the second line
of~\eqref{eq:twochanges}. In both strips the direction of travel
agrees with the sign of $Z$. Each graph for $d>0$ is an arc of
the field in positive time, recovered by integrating $\dd z/Z$.
This proves Proposition~\ref{prop:pass}.

\section{The first return and the choice of parameters}\label{sec:return}

Use $s=F|_\Sigma$ as in~\eqref{eq:section}. For large fixed $R$,
define a map $\Pi_{R,0}(s,\eps)$ as follows. Follow the reference
flow from $\Sigma$. At each successive hit $(a,z_0)$ of the two
lines, replace $a$ by $p_{z_0}(a,\eps)$ and continue along the
reference flow from the new point. Record the energy at the next
hit of $\Sigma$. The subscript $0$ refers to this composition,
without assigning a vector field to $d=0$.

\begin{proposition}\label{prop:return}
For all sufficiently large fixed $R$ there is an $\eps_0>0$ such
that $\Pi_{R,0}$ is well defined and $C^2$ on a neighborhood of
$\I\times[-\eps_0,\eps_0]$. For all sufficiently small $d>0$ the
first return $\Pi_{R,d}$ of~\eqref{eq:rat} on this compact set
exists and converges to $\Pi_{R,0}$ in $C^1$. Moreover,
\begin{align}
 \Pi_{R,0}(s,0)&=s,\notag\\
 \partial_\eps\Pi_{R,0}(s,0)
  &=\frac{\pi}{K}\big[\M(s)+P(s)-P_R(s)\big].\label{eq:variation}
\end{align}
All the returning arcs for $d>0$ lie in the interior of $\A$.
\end{proposition}

\begin{proof}
For a fixed $s\in\I$, the reference circuit has $3m-2$ crossings
at $z=0$, two at $z=-2R$, and a single return to $\Sigma$.
Every crossing is transverse. In a small box about each horizontal
crossing take sections at fixed heights $z=z_0\pm h_0$ on opposite
sides of the line. We may take disjoint boxes in which $-g'(t)$ is
bounded away from zero. The compact arcs between boxes, divided
at $\Sigma$, stay away from the two lines. At $\eps=0$ the limiting
passages are identities. Thus the successive reference arcs and
the inserted maps compose on a neighborhood of $(s,0)$, in the
same order, by smooth dependence of transverse hitting maps. The
composition is $C^2$.

For positive width, in the portions $h\le |z-z_0|\le h_0$ of each
box the equations for $\dd t/\dd z$ converge to the reference
equation, uniformly with one $(t,\eps)$ derivative. For $z_0=0$,
the difference from $D/(-g')$ is bounded in this norm by
\begin{equation}\label{eq:tail}
       C\left(\frac{d^2}{|z|^2}+\frac{\rho^2}{|z|^3}
                 +\frac{\mu}{|z|^2}+d\right).
\end{equation}
Indeed $Z+g'=d^2(W+g')/(z^2+d^2)$, so $|Z|$ stays bounded
below, and the other bounds follow term by term from
\eqref{eq:coeff}. For $z_0=-2R$ the term involving $B$ is
$O(d/h^2)$ and the other terms converge smoothly. These bounds
tend to zero since $h=d^{1/4}$. Hence the maps between fixed
sections and strip boundaries converge in $C^1$ to the
corresponding reference maps ending or starting at $z=z_0$.

Between the two strip boundaries apply
Proposition~\ref{prop:pass}. At $z_0=0$ the graph may leave the
box in the horizontal direction. Only its endpoints need to be
in the box, and they are there for small $|\eps|$ and $d$.
Throughout the excursion $|t|<1$ and $|z|\le h$, so it lies in
the interior of $\A$. The passages at the turns remain near the
turns, by the integrated bound in Lemma~\ref{lem:exit}. On the
intervening compact arcs ordinary smooth dependence gives $C^1$
convergence of hitting maps and keeps the arcs in the interior
of $\A$. Shrinking the neighborhood of $(s,0)$ if needed, one
can compose all the maps for small $d>0$.

This composition is a \emph{first} return. The central strip lies
above the ray, and the turn passages have $|t|>1$. Away from
departure and arrival the remaining reference arcs avoid the
closed ray by a positive distance. Near both ends $\dot t<0$
persists in a flow box. Thus no earlier hit occurs. A finite
cover of $\I$ yields common bounds on $|\eps|$ and $d$ and the
asserted convergence.

In energy coordinates each reference transition is the identity.
At $\eps=0$ the same holds for all the inserted maps, so the
parameter derivative of their composition is the sum of their
parameter derivatives there. The real crossings contribute
$(\pi/K)\sum_{g(a)=s,\,a\in\R} f(a)$ by~\eqref{eq:twochanges}.
The turns contribute $-(\pi/K)P_R(s)$ since
$\sgn g'(\alpha_\pm)=\pm1$. This proves~\eqref{eq:variation}.
\end{proof}

\subsection{Simultaneous persistence of the fixed points}\label{sec:points}

Choose $K-1$ simple zeros of $\M$ inside each $I_i$. As in
Proposition~\ref{prop:branches}, enclose them in disjoint compact
subintervals where $\M'$ is nonzero and $\M$ has opposite signs
at the two ends. For $\eps\ne0$ let
\[
      \Phi_{R,d,\eps}(s)=\frac{K}{\pi\eps}
                              \big(\Pi_{R,d}(s,\eps)-s\big).
\]
We claim that $\Phi_{R,d,\eps}$ can be made arbitrarily close to
$\M$ in $C^1(\I)$ with one set of parameters.

First choose $R$ large so that $P_R$ is close to $P$ by
Lemma~\ref{lem:turns}. For this $R$,
\[
  \Phi_{R,0,\eps}(s)
     =\frac K\pi\int_0^1\partial_\eps\Pi_{R,0}(s,v\eps)\,\dd v
          \longrightarrow \M(s)+P(s)-P_R(s)
\]
in $C^1(\I)$ as $\eps\to0$, by Proposition~\ref{prop:return}.
Fix a sufficiently small $\eps>0$. Finally
$\Phi_{R,d,\eps}\to\Phi_{R,0,\eps}$ in $C^1(\I)$ as $d\downarrow0$,
by the same proposition. This proves the claim. In particular the
errors in the last two approximations may be taken small compared
with every one of the scales $e_i r_i^K$ in~\eqref{eq:profile}.
No estimate uniform in $b$ is needed.

With these choices there is a simple fixed point of $\Pi_{R,d}$
in every selected interval. We can also require
$\partial_s\Pi_{R,d}>1/2$ there, because
$\partial_s\Pi_{R,0}(s,0)=1$. At a simple fixed point the derivative
differs from $1$, so the corresponding periodic orbit is hyperbolic.
It is isolated among periodic orbits. Indeed any orbit confined to
a sufficiently small tubular neighborhood makes successive crossings
of a local section, and an increasing map of an interval has no
periodic points other than fixed points. Here the fixed point is
locally unique. Since the circuit is a first return, the periodic
image has just one point on $\Sigma$. Distinct fixed points therefore
give distinct cycles.

\subsection{Nesting and the return between cycles}\label{sec:nesting}

Nesting follows from the single transverse intersection. Indeed each
periodic image is a Jordan curve. Moving up $\Sigma$ from below
the curve, one enters its bounded complementary component at the
unique intersection and stays there up to the end of the open ray.
Two distinct periodic images are disjoint by uniqueness of solutions.
Hence if the intersection of $C_2$ lies above that of $C_1$, the
whole of $C_2$ lies inside $C_1$. So does its bounded complementary
component, since the closure of the exterior of $C_1$ is connected,
unbounded and disjoint from $C_2$.

The fixed points suffice for the lower bound on $H(n)$. To
establish the assertion about the whole segment in
Theorem~\ref{thm:main}, we must also show that they belong to
one connected domain of the first-return map. The gaps between
the intervals $I_i$ may contain critical values
of $g$. There we cannot use the transverse crossings of $z=0$
from Proposition~\ref{prop:return}. Instead we follow two arcs from
the lower ray, one forward and one backward in time, and match them
on the upper ray $\Sigma^+=\{(0,z):z>-2R\}$.

\begin{proposition}\label{prop:gaps}
For all sufficiently large $R$, let $[x_-,x_+]$ be the smallest
closed interval containing the ordinates on $\Sigma$ of energies
in $\I$. For all sufficiently small positive $\eps,d$ the field
\eqref{eq:rat} has a real analytic first-return map at every ordinate in
$[x_-,x_+]$. The open arc before each return avoids the closed ray
$\overline\Sigma$.
\end{proposition}

\begin{proof}
Choose constants
\[
 h_g>2\big(m+\max_{|t|\le1}|g(t)|\big),\qquad
 k_g>2\max_{|t|\le1}|g'(t)|
\]
and take $R>h_g+k_g$ sufficiently large. For any energy
$s\in[\min\I,\max\I]$, the upper reference arc at $t=\pm1$ has
$|z|\le2|s-g(t)|<h_g$ by~\eqref{eq:F}. Also $g(t)>\max\I$ for
$|t|\ge1$, since $g$ tends to $+\infty$ and every real root at
energy $\max\I$ lies in $(-1,1)$.

\emph{Outer arcs.}
From $\Sigma$ to the upper arc at $t=-1$ the only passage through
either horizontal line is at the left turn. From the upper arc at
$t=1$ to $\Sigma$ it is at the right turn. The turn calculation in
Section~\ref{sec:pass} uses only $g'\ne0$ at the turn. Thus, as in
the proof of Proposition~\ref{prop:return}, both transitions exist
locally and tend to the identity in energy as $(\eps,d)\to(0,0)$.
On the right let $\mathcal E_{\eps,d}$ take the energy on $t=1$ to
the arrival energy on $\Sigma$. For each $s$ choose $\beta>0$
small enough that the transition exists on $[s-\beta,s+\beta]$.
For all small $\eps,d>0$,
\[
       \mathcal E_{\eps,d}(s-\beta)<s-\beta/2,\qquad
       \mathcal E_{\eps,d}(s+\beta)>s+\beta/2 .
\]
Every terminal energy between $s-\beta/2$ and $s+\beta/2$
is attained, by continuity. Starting there and reversing time
therefore leads to $t=1$ with $|z|<h_g$ after shrinking $\beta$.
Both outer arcs stay strictly on their respective sides of $t=0$
except on $\Sigma$, by closeness off the turn strips, the bound
on excursions in those strips and transversality at $\Sigma$.
A finite cover now gives a fixed open interval containing
$[x_-,x_+]$ on which both routes from $\Sigma$ exist for all small
$\eps,d>0$. Going forward on the left and backward on the right
they reach $t=-1$ and $t=1$, respectively, with $|z|<h_g$.

\emph{Passage to the upper ray.}
For $\delta=\pm1$ consider the trapezoid
\[
 -1\le\delta t\le0,\qquad |z|\le h_g+k_g(1+\delta t).
\]
Follow $\delta$ times the field, starting on $t=-\delta$.
In both trapezoids $D>1/2$, $J\ge0$ and $B=O(d)$ uniformly, so
\begin{equation}\label{eq:drift}
                  \dot t-\Omega\dot z=D+\eps J-\eps B>0 ,
\end{equation}
where dots still denote the original field. On the sloping sides
$|\dot z|<k_g\dot t$ by convergence to~\eqref{eq:ref} away from both
horizontal lines. Thus the oriented field points inward there. Since
$\Omega=0$ at $t=0,\pm1$, it points inward at $t=-\delta$ and outward
at $t=0$.

To prove exit in finite time, we need to allow for reversals of
$\dot t$ in the interior. Fix $\eps,d$ and put
\[
 \psi=t(1-t^2),\qquad p_\rho=(c-2)t^2+\rho,\qquad
 \Lambda=(1-u)p_\rho+cu,\qquad \sigma_\rho=\psi'+c-p_\rho .
\]
Then $\Lambda\ge\min(\rho,c)>0$ and $\Lambda \Omega=\psi u_z$. We seek a positive integrating
factor $Q(t)$ for the form $\Lambda(\dd t-\Omega\,\dd z)$, which is positive
along the flow by~\eqref{eq:drift}. Exactness would require
$(Q\psi)'=Q(p_\rho-c)$, or $Q'/Q=-\sigma_\rho/\psi$ away from the zeros of
$\psi$. To regularize this equation, for $\vartheta>0$ set
$\varphi=\vartheta/(\psi^2+\vartheta)$ and take $Q(t)>0$ with
$Q'/Q=-\sigma_\rho\psi/(\psi^2+\vartheta)$. Define
\[
 \mathcal T(t,z)=\int_0^t Q(v)\big[p_\rho(v)+\varphi(v)(\sigma_\rho(v)^2+1)\big]\,\dd v
                                  -Q(t)\psi(t)u(z) .
\]
Differentiation gives
\begin{equation}\label{eq:clock}
 \frac{\dot{\mathcal T}}{Q}=\Lambda(\dot t-\Omega\dot z)+\varphi(\sigma_\rho^2+1-\sigma_\rho u)\dot t .
\end{equation}
The first term has a positive minimum by~\eqref{eq:drift}.
Since $0\le u<1$, we have $\sigma_\rho^2+1-\sigma_\rho u>0$. Near the zeros of
$\psi$, $\dot t>0$. On the rest of the two trapezoids $\varphi$ tends
uniformly to zero as $\vartheta\downarrow0$. Fixing $\vartheta$ small enough
therefore bounds $\dot{\mathcal T}$ below by a positive constant. Along the
oriented field the same bound holds for the rate of change of
$\delta\mathcal T$. A solution remaining in the compact trapezoid could
be continued indefinitely, whereas $\delta\mathcal T$ is bounded there.
Consequently the arc exits at $t=0$, on $\Sigma^+$.

\emph{Matching the arcs.}
Let $f_-(x),f_+(x)$ be the upper ordinates reached from lower
ordinate $x$ on the left and right, respectively. Both maps are
continuous by transversality and injective by uniqueness, since
the open arcs avoid $t=0$. On that line $\dot t=D$ exactly, as
$\Omega,J,S_R$ vanish there. Thus every crossing of $\Sigma^+$ is
from left to right in forward time.

The two endpoint returns $x_-\mapsto x_-'$ and $x_+\mapsto x_+'$
exist by Proposition~\ref{prop:return}. Each arc starts to the left
and arrives from the right of $t=0$. In between it avoids
$\overline\Sigma$ by the proof of that proposition. Thus it crosses
$\Sigma^+$, and does so exactly once because all upper crossings
have the same direction. Also $x_-'\to x_-$ and $x_+'\to x_+$ as $(\eps,d)\to(0,0)$,
so $f_+$ is defined between $x_-'$ and $x_+'$. By uniqueness,
\[
                 f_-(x_-)=f_+(x_-'),\qquad f_-(x_+)=f_+(x_+').
\]
For $x_-\le x\le x_+$, strict monotonicity puts $f_-(x)$ between
these two values. The intermediate value theorem gives $y$ with
$f_+(y)=f_-(x)$. Joining the arcs gives a first return from $x$
to $y$ with no intervening hit of $\overline\Sigma$. The field
is real analytic at positive width. Transverse arrival gives a
real analytic hitting time by the implicit function theorem, and
the arc's avoidance of the closed ray away from departure and
arrival makes the nearby hits first returns.
\end{proof}

These requirements on $R,\eps,d$ are compatible with the successive
choices in Section~\ref{sec:points}. For fixed positive parameters,
each return persists for nearby initial ordinates and small $C^1$
perturbations of the field on a compact neighborhood of its arc.
Indeed the middle of the arc stays away from $\overline\Sigma$,
and transverse flow boxes control departure and arrival. A finite
cover of $[x_-,x_+]$ gives persistence on the whole interval.
For analytic perturbations the resulting map is again real
analytic there. The simple fixed points persist in the interior with positive
multipliers different from one. Their single transverse intersections
again imply nesting.

\section{Polynomial degree and completion of the proof}\label{sec:degree}

\subsection{Clearing denominators}
Fix $R,\eps,d$ as in Section~\ref{sec:return}. Write
\[
             E(t)=\prod_{j=1}^m(t^2+p_j^2),\qquad g'=U_g/E^2 .
\]
Since $gE$ has degree $3m$, $\deg U_g\le5m-1$. Multiply both
components of~\eqref{eq:rat} by
\begin{align*}
 \D={}& E^2(z^2+d^2)(z^2+\rho^2)
              \big(cz^2+(c-2)\rho^2 t^2+\rho^3\big)\\
     &{}\cdot (z^2+\mu^2W^2+\mu^4)\big((z+2R)^2+d^2\big).
\end{align*}
This factor is strictly positive. The resulting polynomial field
$(U_1,U_2)$ has the same oriented orbits and return maps.

Give $t$ weight $1$ and $z$ weight $m$. Write $\wdeg$ for
the largest weight $a+mk$ among monomials $t^a z^k$ with nonzero
coefficient. Table~\ref{tab:weight} gives bounds before cancellation,
using denominator $E^2(z^2+d^2)$ for $Z$.
\par
\begin{table}[htb]
\centering\caption{Weighted degree bounds for the five terms of the rational field.}
\label{tab:weight}\smallskip
\begin{tabular}{@{}lccccc@{}}
\toprule
Weighted degree & $D$ & $Z$ & $\Omega$ & $J$ & $B$\\
\midrule
Numerator   & $m$ & $10m$ & $m+3$ & $12m+2$ & $2m+3$\\
Denominator & $0$ & $6m$  & $4m$  & $12m$   & $2m$\\
\bottomrule
\end{tabular}
\end{table}
Indeed the numerator of $Z$ is $-z^2U_g+d^2WE^2$, and
$\deg W\le6m$, $\deg S_R\le2m+3$. For each term of
$U_1=\D(D+Z\Omega+\eps J-\eps B)$ add the weights of its
numerators and of the unused denominator factors. This gives,
in order, $25m$, $25m+3$, $24m+2$ and $24m+3$. For $U_2=\D Z$
the bound is $10m+4m+12m+2m$. Thus
\begin{equation}\label{eq:degrees}
            \wdeg U_1\le25m+3,\qquad \wdeg U_2\le28m .
\end{equation}

\subsection{Approximation after a shear}
In Lundberg's substitution on sheared circles~\cite[Lemma~6]{Lundberg},
one replaces powers of the first coordinate by a mixed monomial
and uses at most one factor of the transverse coordinate. We
allow arbitrary powers of that coordinate, apply the replacement
to both components, and then multiply by the Jacobian of the shear. Use the global diffeomorphism
\begin{equation}\label{eq:shear}
             x=t,\qquad y=t^b+\kappa z,\qquad \kappa>0 .
\end{equation}
For a polynomial $U_j$ form $\widehat U_j$ by linear extension
of the rule
\begin{equation}\label{eq:lift}
   t^{bq+r}z^k \ \longmapsto\
      x^r y^q\left(\frac{y-x^b}{\kappa}\right)^k,\qquad 0\le r<b.
\end{equation}
In $(x,y)$ take the field
\begin{equation}\label{eq:physical}
        \dot x=\widehat U_1,\qquad
        \dot y=b x^{b-1}\widehat U_1+\kappa\widehat U_2 .
\end{equation}
On pulling the field back by~\eqref{eq:shear}, the term
$b x^{b-1}\widehat U_1$ cancels. The two components in $(t,z)$
are precisely $\widehat U_j(t,t^b+\kappa z)$. Each substituted
monomial pulls back to $t^r(t^b+\kappa z)^q z^k$, which tends
to $t^{bq+r}z^k$ in $C^1$ on every compact set as $\kappa\to0$.
This gives $C^1$ convergence of the pulled-back field to $(U_1,U_2)$
on the compact neighborhoods used in Section~\ref{sec:nesting}.

For $w=bq+r+b^2k$, the total degree on the right of~\eqref{eq:lift}
is at most
\[
                 r+q+bk\le b-1+\lfloor w/b\rfloor .
\]
By~\eqref{eq:degrees} and $25m+3\le26m$ since $m=b^2\ge4$,
\[
        \deg\widehat U_1\le27b-1,\qquad
        \deg\widehat U_2\le29b-1 .
\]
The degree of~\eqref{eq:physical} is therefore at most
$\max\{28b-2,29b-1\}=29b-1$. The larger bound comes from
$28m$ for the vertical component and the remainder of size at most
$b-1$ in the substitution. Of this $28m$, the denominator of $J$
alone costs $12m$ through $W^2$. The rounding to $26m$ affects
only the smaller bound.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given $n\ge58$, take $b=2\lfloor n/58\rfloor$. Then $b\ge2$
is even and $29b-1<n$. Add $\kappa^2 x^n$ to the second
component of~\eqref{eq:physical}. The field now has degree
exactly $n$. The only change after pullback is the term
$\kappa t^n$ in the vertical component, which tends to zero
in $C^1$ on compact sets for fixed $n$.

By Section~\ref{sec:nesting}, for one sufficiently small $\kappa>0$
the pulled-back field has at least $(m-1)(K-1)$ nested hyperbolic
cycles and the stated return property. The diffeomorphism
\eqref{eq:shear} preserves nesting and takes $\Sigma$ to
$\{(0,y):y<-2\kappa R\}$. The return maps are conjugate by
the section coordinate change, so their multipliers at fixed
points agree.

By~\eqref{eq:mk}, the count is $(m-1)(K-1)=b^6-b^4=N(n)$.
Writing $v_n=n/29$, we have $0\le v_n-b<2$ and
\[
  0\le v_n^6-N(n)=(v_n-b)\sum_{j=0}^5 v_n^{5-j} b^j+b^4
                        \le12v_n^5+v_n^4\le13v_n^5 .
\]
This proves both conclusions of~\eqref{eq:asymp} since
$H(n)\ge N(n)$.
\end{proof}

The same proof without the added monomial gives at least
$(b^2-1)b^4$ nested hyperbolic cycles in degree at most $29b-1$
for every even $b\ge2$. The construction is existential in its
parameters. In particular it gives no estimate on the size of
the coefficients needed as $b$ grows.

\section{Degree constraints and further questions}\label{sec:limits}

\subsection{Balancing the degrees}\label{sec:balance}

The power $K$ gives order $mK$ zeros with trace degree of order
$K/m$. Thus $K$ can grow quadratically in $m$ at linear cost
in trace degree. For each nonzero polynomial $U$,
substitution~\eqref{eq:lift} gives
\[
    \deg\widehat U\le b-1+\lfloor(\deg_t U)/b\rfloor+b\deg_z U .
\]
This explains the weights $1,b^2$. If $\deg_t U=O(m)$ and
$\deg_z U$ is bounded, then $\deg\widehat U=O(b+m/b)$.
Taking $b$ of order $\sqrt m$ balances the two terms.

\begin{proposition}\label{prop:balance}
Let $b\ge1$ and even $m\ge2$ be independent integers. Take odd
$K\ge2m$, the function $g$ of~\eqref{eq:g}, and
$S_R(t)=tP_K(Q_R(t))/T_R$ as in Lemma~\ref{lem:turns}.
Use the degree-$6m$ polynomial $W$ of Section~\ref{sec:branches},
the same clearing factor $\D$ and substitution~\eqref{eq:lift},
with positive parameters. If the resulting field has degree at most
$n$, then
\[
           (m-1)(K-1)<\frac{n^6}{16\cdot66^3}.
\]
For an arbitrary real polynomial $W$ the bound $n^6/66^3$ holds.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:exact-trace},
$D_P=\deg P_K=1+\lfloor K/m\rfloor$. We use two restrictions
on the horizontal component.
First, the coefficient of $x^{11b}$ in $\widehat U_1(x,0)$ is
\[
    (-1/\kappa)^{11}[z^{11}]U_1(0,z)
                  =(-1/\kappa)^{11}\frac{cE(0)^2}{2R}\ne0 .
\]
Indeed only monomials $t^r z^k$ with $0\le r<b$ survive at
$y=0$, and $r+bk=11b$ requires $r=0,\ k=11$.
At $t=0$ the horizontal component is $\D D$. Thus $11b\le n$.

Second, $\widehat U_1(t,t^b)=U_1(t,0)$ has degree at most $bn$.
On $z=0$ the factors $E^2$ and $(c-2)\rho^2t^2+\rho^3$ in
$\D$ contribute degree $4m+2$. The factor $\mu^2 W^2+\mu^4$
contributes another $12m$ for the chosen $W$. Here $\Omega=0$,
$J=O(t^2)$ as $|t|\to\infty$, and $B$ is a nonzero constant
multiple of $S_R$, of degree $2D_P+1$. Thus $-\eps B$ gives
the leading growth. Combining both restrictions gives
\[
              16m+2D_P+3\le bn\le n^2/11 .
\]
The arithmetic--geometric mean inequality applied to $4m,4m,D_P$
gives $16m^2D_P<(n^2/66)^3$. For arbitrary $W$ omit the
contribution $12m$ and apply the inequality to $m,m,D_P$.
In both cases $(m-1)(K-1)\le m^2D_P$.
\end{proof}

The sharper bound is $29^6/(16\cdot66^3)\simeq129$ times the
leading term in~\eqref{eq:asymp}. Both bounds concern only the
prescribed count. How much can one improve the coefficient by
balancing the degrees? Could a lower-degree approximation to the
trace on the selected intervals, or a different flow realizing the
power, improve the exponent?

\subsection{Comparison with one moving residue}\label{sec:residue}

Lu~\cite[Theorem~1.2]{Residue} gives two-sided quartic bounds
for the maximal zero count in a class of first variations
represented by one moving residue, for sufficiently large degree
$D$. The upper bound holds for every $D\ge1$, even for removable
marked points~\cite[Proposition~2.1]{Residue}.

In \cite[Definition~1.1]{Residue} a fixed analytic family of fields
of degree at most $D$ starts from a connected period annulus with
a polynomial first integral $H_0$ of degree at most $D+1$.

Fix a compact interval of positive length in the interior of
the energy range. On a connected open
neighborhood of that interval the first variation must be
nontrivial and have, in our notation, the exact form
\[
   u_0(s)\bigg[\Rea\bigg(\gamma
   \operatorname*{Res}_{z(s)}
    \left.\frac{P_0\,\dd x+Q_0\,\dd y}{S_0}\right|_{H_0=s}
                      \bigg)-c_0\bigg].
\]
Here $u_0$ is positive and real analytic, $\gamma\in\C\setminus\{0\}$
and $c_0\in\R$ are constants, and $z(s)\in\C^2$ is an analytic
choice of a transverse intersection of $S_0=0$ with $H_0=s$.
The marked point can be nonreal. The fixed complex polynomials
$P_0,Q_0,S_0$ have physical total degrees at most $D$,
with $\deg S_0\ge1$. Lu calls the representation genuine when
the residue is nowhere zero on the neighborhood.
Under these hypotheses the first variation has at most $4D^3(D+1)$
zeros on the compact interval, counted with multiplicity.

Equation~\eqref{eq:idea} gives no such identity for the first
variation of the polynomial field. At zero width there is only
a composition of limiting maps. Its first variation still has
a correction error $P-P_R$ in~\eqref{eq:variation}. At positive
width the return at zero perturbation need not be the identity.
We approximate $\M$ on disjoint intervals by a scaled displacement.
Thus the exact representation required by Definition~1.1 is
absent from the argument.

For the auxiliary calculation we use Lu's argument for a
rational inverse branch~\cite[\S4, discussion after Lemma~4.1]{Residue}.
The rational function $f=g't^{K+1}$ has
$2m$ double poles and a pole of order $K+m$ at infinity, hence
degree $K+5m$. Clear denominators in
\begin{equation}\label{eq:pair-equations}
                     g(w)=g(v),\qquad f(w)+f(v)=0 .
\end{equation}
The resulting equations have bidegrees $(3m,3m)$ and
$(K+5m,K+5m)$. On $\mathbb P^1\times\mathbb P^1$, discarding
points on common curve components, there are at most
\begin{equation}\label{eq:pair-bound}
                         6m(K+5m)
\end{equation}
distinct intersections. This includes nontransverse intersections
and points at infinity. At a simple zero in~\eqref{eq:idea}
we have $v=\bar w$. The first equation defines a smooth local
curve parametrized by the common energy, since $g'$ is nonzero
on both branches. Along this curve the second equation has
nonzero derivative. Thus the intersection is transverse and
counted by~\eqref{eq:pair-bound}, which is of order $b^6$.

We give a dimension proof of~\eqref{eq:pair-bound}. Any finite set
of the indicated intersections fits in a product of affine
charts. Linear changes of homogeneous coordinates preserve the
two degree bounds. Divide out the common factors in this chart
and call the coprime polynomials $\Phi_1,\Phi_2$. Write
$\mathbf d=(d_1,d_2)$ and $\mathbf e=(e_1,e_2)$ for their respective
bidegrees. For $\mathbf k=(k_1,k_2)$ with nonnegative integer entries
let $V_{\mathbf k}$ consist of polynomials of coordinate degrees at
most $k_1,k_2$, so $\dim V_{\mathbf k}=(k_1+1)(k_2+1)$.
By coprimality the map
\[
 V_{\mathbf k+\mathbf e}\oplus V_{\mathbf k+\mathbf d}
 \longrightarrow V_{\mathbf k+\mathbf d+\mathbf e},\qquad
 (T_1,T_2)\longmapsto \Phi_1 T_1+\Phi_2 T_2
\]
has kernel $\{(-\Phi_2 T,\Phi_1 T):T\in V_{\mathbf k}\}$.
Its image therefore has codimension $d_1 e_2+d_2 e_1\le6m(K+5m)$.
The image vanishes on the chosen set. For large $k_1,k_2$,
evaluation on that set is onto by interpolation, giving the bound.
These bidegrees govern the auxiliary equations. The physical
degree is bounded separately in Section~\ref{sec:degree}.

\subsection{Equilibria}\label{sec:eqpts}

\begin{proposition}\label{prop:eqpts}
With the parameters of Theorem~\ref{thm:main}, the degree-$n$
field of Section~\ref{sec:degree} can be chosen so that at least
$3b^2-3$ distinct equilibria lie inside every counted cycle and
there are at most $n(27b-1)$ equilibria in the entire plane.
\end{proposition}

\begin{proof}
Fix $s\in\I$ and order its real preimages as
$-1<a_1<\cdots<a_{3m-2}<1$. The signs of $g'(a_j)$ alternate
because these are consecutive simple roots of $g-s$.
For large $R$ the box $|t|\le1$, $|z+2R|\le1$ lies in $F<-M$.
Consider the rectangles cut out of it by $a_j\le t\le a_{j+1}$.
On the vertical sides the velocity $Z$ has the strict sign
of $-g'$ by the sign of $W$. On the top and bottom,
as $d\downarrow0$ at fixed $\eps,R$, the horizontal velocity
converges uniformly to $1/(2R)$ and $-1/(2R)$, respectively.
Clearing denominators preserves the opposite signs on each
pair of sides. Once $d$ is fixed, the pullback of the degree-$n$
field preserves them for small $\kappa$. Applying the
Poincar\'e--Miranda theorem to the vertical and horizontal
velocities in that order gives a zero inside each rectangle.

The counted orbits stay in the interior of $\A$ by
Proposition~\ref{prop:return} and persistence under pullback.
Each meets $\Sigma$ below $-2R-1$, so $(0,-2R-1/2)$ lies inside
each orbit. The whole box does too, by connectedness and
disjointness from $\A$. The shear preserves this inclusion.

For the upper bound, put $D_1=27b-1$, $L=nD_1$ and
$\tau=1/\kappa$. In~\eqref{eq:physical} with the added
$\kappa^2x^n$ term, set $\dot x=0$ and divide $\dot y$ by
$\kappa^2$. The equilibrium equations become
\[
       A_\tau=\widehat U_1=0,\qquad B_\tau=x^n+\tau\widehat U_2=0 .
\]
The coefficients are polynomials in $\tau$ by~\eqref{eq:lift}.
The degrees in $(x,y)$ are at most $D_1$ and $n$.
Specializing to $\tau=0$ gives $B_0=x^n$ and, since $S_R(0)=0$,
$A_0(0,0)=U_1(0,0)=\D(0,0)>0$.

In the space of polynomials of degree at most $L$, take one
column per monomial $x^iy^j$ with $i+j\le L$,
\[
 \begin{cases}
   B_\tau x^{i-n}y^j, & i\ge n,\\
   A_\tau x^iy^j,     & i<n,\quad i+j\le L-D_1,\\
   x^iy^j,            & i<n,\quad i+j>L-D_1 .
 \end{cases}
\]
Ordered by total degree, their coefficient matrix is triangular
at $\tau=0$ with diagonal entries $1$ or $A_0(0,0)$.
Its determinant is a nonzero polynomial in $\tau$, so these
columns form a basis for all sufficiently small $\kappa>0$.
Only the last group can be nonzero at equilibria. It has at
most $nD_1=L$ members, indexed by $i$ and $L-i-j$.
Yet evaluation at any $L+1$ distinct points has rank $L+1$.
Indeed, a product of $L$ affine linear factors can separate
each point from all the others. This proves the upper bound.
\end{proof}

Since $29b\le n<58b$, both bounds have order $n^2$.
Whether sixth-power growth in one nest is possible with a
single equilibrium remains open.

\section*{Supplementary material}
\phantomsection\addcontentsline{toc}{section}{Supplementary material}
The Lean~4.19.0 supplement proves Theorem~\ref{thm:main},
Lemma~\ref{lem:exact-trace}, Propositions~\ref{prop:balance}
and~\ref{prop:eqpts}, and the intersection bound~\eqref{eq:pair-bound}.
Appendix~\ref{app:lean} describes the statements and verification.
The project guide lists the code adapted from earlier projects,
including~\cite{Nests}. The supplement's software is available
under the Zero-Clause BSD license (0BSD).

\par\smallskip\noindent\textit{Use of artificial intelligence.}
AI tools including OpenAI Codex assisted with the mathematical
argument, formalization, verification and exposition.
Responsibility for the mathematics and its presentation rests
with the authors.

\clearpage
\appendix
\section{Formal statements and verification}\label{app:lean}
The following listing gives the type of \identifier{nested\_trajectories}
with the line numbers of \identifier{FullStatement.lean}. It uses
only Mathlib definitions. Here \identifier{P} denotes the physical
return map, and \identifier{r} lists the ordinates on the ray.
\par\medskip
\begingroup
\newcommand{\leanline}[3]{\noindent\makebox[1.4em][r]{\textcolor{black!60}{#1}}%
  \hspace{1em}\hspace*{#2\fontdimen2\font}#3\par}
\fontencoding{T1}\ttfamily\fontsize{10pt}{11.55pt}\selectfont
\setlength{\parindent}{0pt}
\leanline{14}{0}{theorem nested\_trajectories (n : $\mathbb N$) (hn : 58 $\le$ n) :}
\leanline{15}{4}{let b := 2 * (n / 58)}
\leanline{16}{4}{let Index := Fin ((b\textasciicircum{}2 - 1) * b\textasciicircum{}4)}
\leanline{17}{4}{let Plane := Fin 2 $\to$ $\mathbb R$}
\leanline{18}{4}{let pt := fun y : $\mathbb R$ => (![0,y] : Plane)}
\leanline{19}{4}{let inside := fun C : Set Plane =>}
\leanline{20}{6}{\{x | x $\notin$ C $\wedge$ Bornology.IsBounded (connectedComponentIn C${}^{\rm c}$ x)\}}
\leanline{21}{4}{$\exists$ V : Fin 2 $\to$ MvPolynomial (Fin 2) $\mathbb R$,}
\leanline{22}{6}{($\forall$ j, (V j).totalDegree $\le$ n) $\wedge$ (V 1).totalDegree = n $\wedge$}
\leanline{23}{6}{$\exists$ (cut : $\mathbb R$) (P : $\mathbb R$ $\to$ $\mathbb R$) ($\gamma$ : Index $\to$ $\mathbb R$ $\to$ Plane) (r : Index $\to$ $\mathbb R$),}
\leanline{24}{8}{let C := fun i => range ($\gamma$ i)}
\leanline{25}{8}{let v := fun (x : Plane) j => MvPolynomial.eval x (V j)}
\leanline{26}{8}{let periodic := fun z : $\mathbb R$ $\to$ Plane =>}
\leanline{27}{10}{($\forall$ t, HasDerivAt z (v (z t)) t) $\wedge$}
\leanline{28}{10}{($\exists$ t, z t $\ne$ z 0) $\wedge$ ($\exists$ T : $\mathbb R$, 0 < T $\wedge$ $\forall$ t, z (t + T) = z t)}
\leanline{29}{8}{let first := fun (x y T : $\mathbb R$) (z : $\mathbb R$ $\to$ Plane) =>}
\leanline{30}{10}{x < cut $\wedge$ y < cut $\wedge$ v (pt x) 0 $\ne$ 0 $\wedge$ 0 < T $\wedge$}
\leanline{31}{10}{z 0 = pt x $\wedge$ z T = pt y $\wedge$}
\leanline{32}{10}{($\forall$ t $\in$ Icc 0 T, HasDerivAt z (v (z t)) t) $\wedge$}
\leanline{33}{10}{($\forall$ t $\in$ Ioo 0 T, $\forall$ u < cut, z t $\ne$ pt u)}
\leanline{34}{8}{Function.Injective C $\wedge$ Function.Injective r $\wedge$}
\leanline{35}{8}{($\forall$ i, periodic ($\gamma$ i) $\wedge$}
\leanline{36}{10}{($\exists$ U : Set Plane, IsOpen U $\wedge$ C i $\subseteq$ U $\wedge$}
\leanline{37}{12}{$\forall$ z, periodic z $\to$ range z $\subseteq$ U $\to$ range z = C i) $\wedge$}
\leanline{38}{10}{C i $\cap$ (pt {\char39}{\char39} Iio cut) = \{pt (r i)\} $\wedge$}
\leanline{39}{10}{($\exists$ T z, first (r i) (r i) T z $\wedge$ z {\char39}{\char39} Icc 0 T = C i) $\wedge$}
\leanline{40}{10}{P (r i) = r i $\wedge$ 0 < deriv P (r i) $\wedge$ deriv P (r i) $\ne$ 1 $\wedge$}
\leanline{41}{10}{($\forall{}^{\rm f}$ y in $\mathcal N$ (r i), $\exists$ T z, first y (P y) T z)) $\wedge$}
\leanline{42}{8}{($\exists$ x : Plane, $\forall$ i, x $\in$ inside (C i) $\wedge$}
\leanline{43}{10}{connectedComponentIn (C i)${}^{\rm c}$ x = inside (C i)) $\wedge$}
\leanline{44}{8}{($\forall$ i j, r i < r j $\to$ C j $\cup$ inside (C j) $\subseteq$ inside (C i)) $\wedge$}
\leanline{45}{8}{($\forall$ i j y, r i $\le$ y $\to$ y $\le$ r j $\to$}
\leanline{46}{10}{ContDiffAt $\mathbb R$ $\top$ P y $\wedge$ $\exists$ T z, first y (P y) T z)}
\endgroup
\medskip
\noindent\textit{Lines 14--25.}
Division on $\mathbb N$ gives the floor in $b$. The finite index
set has $N(n)$ elements. Both components have degree at most
$n$, the second exactly $n$. The set \identifier{inside} consists
of points in bounded complementary components. The field, ray
endpoint and return function are common to all indices.

\noindent\textit{Lines 26--39.}
A periodic trajectory solves the ODE globally and is nonconstant.
A return has positive time and no earlier hit. Images and
ordinates are distinct, each image is isolated among periodic
images, and one circuit covers it with just one ray intersection.

\noindent\textit{Lines 40--46.}
Near each $r_i$, \identifier{P} agrees with the first return,
so $P'(r_i)>0$ is the multiplier. It differs from one, giving
hyperbolicity. A common point selects the unique bounded component.
Each inner cycle and its interior lie in the outer interior.
The last two lines give actual first returns and real analyticity
at every intermediate ordinate, endpoints included. In this
differentiability scale $\top$ is the analytic order. 

\clearpage
\noindent\textbf{The equilibrium statement.}
The theorem \identifier{equilibria\_and\_trajectories}
extends the statement on the preceding page by the three lines below.
In \identifier{Extras/Trajectory.lean}, \identifier{v}
is the velocity from line~25 of the listing and \identifier{C}
is the same family of periodic images as in line~24.
\par\medskip
\begingroup
\fontencoding{T1}\ttfamily\fontsize{10pt}{12pt}\selectfont
\noindent
\{x : Plane | v x = 0\}.encard $\le$ ($\uparrow$(n*(27*b-1)) : $\mathbb N_\infty$) $\wedge$\\
$\exists$ q : Fin (3*b\textasciicircum{}2-3) $\to$ Plane, Function.Injective q $\wedge$\\
\hspace*{2\fontdimen2\font}($\forall$ j, v (q j) = 0) $\wedge$ $\forall$ i j, q j $\in$ inside (C i)
\par\endgroup
\medskip
The extended cardinality \identifier{encard} equals infinity on
infinite sets. Thus the first conjunct implies finiteness in
the whole real plane. The injection in the second gives one
list of distinct equilibria shared by all the interiors. To
preserve enclosure, the proof keeps the selected arcs disjoint
from the box of Section~\ref{sec:eqpts}, first in the rational
flow and then in the polynomial approximation.

\par\medskip\noindent\textbf{Where to find the proofs.}
Table~\ref{tab:lean} gives the principal declaration names in the
namespace \identifier{Sextic}.
\begin{table}[ht]
\centering\caption{Statements in the Lean supplement.}
\label{tab:lean}\smallskip
\begin{tabular}{@{}ll@{}}
\toprule
Result & Declaration\\
\midrule
Theorem~\ref{thm:main} & \identifier{theorem\_1\_1}\\
Remark~\ref{rem:upper}, exact degrees & \identifier{pedregal\_thresholds}\\
Table~\ref{tab:compare}, all four rows & \identifier{Benchmarks.table}\\
Lemma~\ref{lem:exact-trace} & \identifier{lemma\_2\_2}\\
Proposition~\ref{prop:balance}, both bounds & \identifier{proposition\_8\_1}\\
Equations~\eqref{eq:pair-equations}--\eqref{eq:pair-bound} & \identifier{Residue.Projective.two\_equations}\\
Simple zeros of~\eqref{eq:idea} & \identifier{Residue.selected\_transverse}\\
All selected intervals & \identifier{Residue.selected\_windows}\\
Proposition~\ref{prop:eqpts} & \identifier{proposition\_8\_2}\\
\bottomrule
\end{tabular}
\end{table}

The trace proof uses Newton sums. In the coefficient formula of
Lemma~\ref{lem:exact-trace} each $(1-L_jv)^{-1}$ can be
replaced by $\sum_{a=0}^{m-1}(L_jv)^a$, since $r<m$.
The formal calculation uses these finite polynomials.
The two bounds in Proposition~\ref{prop:balance} are stated over
the reals in \identifier{Balance.paired\_bound} for the choice of $W$
in Section~\ref{sec:branches} and in \identifier{Balance.arbitrary\_bound}
for general $W$.

For the intersection bound, each projective coordinate is a
complex number or the point at infinity. In a chart containing
the point, no common factor of the two equations may vanish
there. The proof shows that this test is independent of the chart.
The bound counts distinct points. The theorem on the selected
intervals constructs the conjugate pairs and the simple zeros
together and identifies their intersections. The cited results
of other authors, including Lu's theorem, are outside the
scope of the verification.

\par\medskip\noindent\textbf{Verification.}
The supplement includes the sources, pinned library revisions,
build instructions and kernel reports. Starting from an empty
environment, Lean's kernel rechecked all $3\,228$ safe project
declarations and their $50\,142$ library dependencies.
This includes the results in Table~\ref{tab:lean} and both
trajectory statements. The only axioms were \identifier{propext},
\identifier{Classical.choice} and \identifier{Quot.sound}.
The repeat build used new upstream checkouts and cached library
binaries on the same machine. The guide distinguishes the earlier Lean~4.19.0 code used here
from the later public project~\cite{Gerko}.

\end{document}